\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array}
\usepackage{listings,indentfirst,xcolor}
\definecolor{linkblue}{HTML}{0072B2}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\pd}{pd}
\DeclareMathOperator{\gldim}{gl.dim}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\rank}{rank}
\newcommand{\F}{\mathbb F}
\newcommand{\sHom}{\underline{\Hom}}
\newcommand{\sEnd}{\underline{\End}}
\newcommand{\Kb}{K^{\mathrm b}}
\newcommand{\Db}{D^{\mathrm b}}
\newcommand{\Mod}{\operatorname{mod}}
\newcommand{\proj}{\operatorname{proj}}
\numberwithin{equation}{section}
\title[No loop and strong no loop conjectures]{A counterexample to the no loop and strong no loop conjectures}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\textcolor{blue}{tangqy24@mails.tsinghua.edu.cn}}}
\date{December 12, 2026}
\begin{document}
\begin{abstract}
We construct a finite-dimensional algebra over $\F_2$ of finite global
dimension with a simple module admitting a nonzero first self-extension.
This disproves the no loop conjecture (1985) and the strong no loop
conjecture (1993) for Artin algebras.
\end{abstract}
\maketitle
\enlargethispage{3pt}
\setcounter{tocdepth}{2}
\tableofcontents

\section{Introduction}

An Artin algebra is an algebra over a commutative Artinian ring that is
finitely generated as a module over that ring. Let $A$ be such an algebra
and let $S$ be a simple right $A$-module. The
extension quiver has the isomorphism classes of simple modules as vertices,
with an arrow from $S$ to $T$ when $\Ext_A^1(S,T)\ne0$. In particular, a
loop at $S$ records a nonsplit self-extension of $S$. The \emph{no loop
conjecture} asserts that
\begin{equation}\label{eq:noloop}
 \gldim A<\infty\quad\Longrightarrow\quad\Ext_A^1(S,S)=0.
\end{equation}
The \emph{strong no loop conjecture}, attributed to Zacharia \cite[Introduction]{ILP}, asserts the
more precise implication
\begin{equation}\label{eq:strong}
 \pd_A S<\infty\quad\Longrightarrow\quad\Ext_A^1(S,S)=0.
\end{equation}
The general Artin-algebra statement \eqref{eq:strong} is recorded as
Conjecture~(7) on page~410 of Auslander, Reiten and Smal\o\ \cite{ARS}.
The arbitrary-field versions of both statements also appear in
Schr\"oer's account \cite[Conjectures~13.20 and~13.22]{Schroer}.

The trace method underlying the ordinary conjecture goes back to Lenzing's
1969 study of nilpotent elements in rings of finite global dimension
\cite{Lenzing}. Its consequence for finite-dimensional elementary algebras
relates the radical to the additive subgroup generated by commutators.
An elementary algebra over a field $k$ is one whose semisimple quotient
is a product of copies of $k$. Green, Gustafson and Zacharia proved the
ordinary no loop assertion for Artinian rings of global dimension two
in 1985 \cite{GGZ}. In 1990, Igusa gave an algebraic $K$-theoretic
proof over algebraically closed fields \cite{Igusa}. These results connect
the extension quiver with global homological invariants, while
\eqref{eq:strong} asks for information about the projective resolution
of one specified simple module.

The early positive results for the strong assertion concerned classes
where resolutions can be controlled explicitly. Zacharia proved the
monomial case over algebraically closed fields in 1988
\cite[Lemma~2.1]{Zacharia}; the same paper discusses
the ordinary question for arbitrary Artinian rings. Burgess, Fuller,
Green and Zacharia extended such arguments to left monomial rings and
explicitly used the name strong no loops conjecture in 1993
\cite[Corollary~2.4(v)]{BFGZ}. Thus the 1995 formulation in \cite{ARS}
records an earlier question. Marmaridis and Papistas studied the strong
conjecture through extensions of abelian categories \cite{MP}. Further
cases over algebraically closed fields include special biserial algebras
\cite{LM} and mild algebras \cite{Skorodumov}.

In 2011, Igusa, Liu and Paquette proved that a one-dimensional simple module over
a finite-dimensional algebra has no nonzero first self-extension when
its projective dimension is finite \cite[Theorem~2.2]{ILP}. Morita
equivalence gives the assertion for every finite-dimensional algebra
over an algebraically closed field. Their method also proves the assertion
for an Artin algebra when the corner of its radical-square quotient at
the relevant basic primitive idempotent is commutative \cite[\S2]{ILP}.
The local commutativity hypothesis concerns the radical layer as well as
the endomorphism division algebra. In our construction the simple module
has endomorphism field $\F_8$, and the radical layer is twisted by its
Frobenius automorphism.

\begin{theorem}\label{thm:main}
There is a finite-dimensional $\F_2$-algebra $A$ of finite global
dimension and a simple right $A$-module $L$ such that
\[
 \dim_{\F_2}L=3,\qquad \End_A(L)\cong\F_8,
 \qquad \Ext_A^1(L,L)\ne0.
\]
The algebra $A$ is specified by the finite construction in
Section~\ref{sec:finite-global}.
\end{theorem}

\begin{corollary}\label{cor:both}
The no loop and strong no loop conjectures are false for Artin algebras.
The pair $(A,L)$ of Theorem~\ref{thm:main} is a counterexample to both.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:main} contradicts \eqref{eq:noloop}. By the definition
of global dimension,
\[
 \pd_A L\leq\gldim A<\infty.
\]
Together with $\Ext_A^1(L,L)\ne0$, this contradicts \eqref{eq:strong}.
\end{proof}

The construction begins with a $72$-dimensional algebra $E$ and an
explicit right $E$-module $V$ of dimension $72$. A short exact sequence
\[
0\longrightarrow V\longrightarrow V\oplus E\longrightarrow V\longrightarrow0
\]
controls morphisms from $V$. We calculate $\End_E(V)$ by solving a
system of $48$ scalar equations over $\F_8$ and identify the ideal of
maps factoring through projectives. The resulting stable endomorphism
ring is
\[
 \sEnd_E(V)\cong\F_8[t;\sigma]/(t^2),\qquad\sigma(d)=d^2.
\]
For every finite right $E$-module $X$, the exact sequence makes
$\sHom_E(V,X)$ a finite free module over this ring. These free modules provide approximations with a factorization
property that preserves the stable endomorphism ring as a quotient of
the final algebra.

We specify a finite completion of $E\oplus V$ by Iyama's radical-image
iteration \cite[\S2.2]{Iyama}. Its endomorphism algebra has finite global
dimension. An explicit two-term tilting complex and Rickard's theorem
\cite{Rickard} then produce $A$, together with a surjection
$A\twoheadrightarrow\F_8[t;\sigma]/(t^2)$. The regular module of this
quotient gives the required nonsplit self-extension. All coordinate
calculations are proved in the text; Appendix~\ref{app:sage} contains a
complete SageMath program verifying the scalar system.

After extension to an algebraic closure, the three-dimensional simple
module splits into three distinct simple modules, and the Frobenius
twist gives extensions between these distinct summands. Section~\ref{sec:field}
describes this change of scalars explicitly.

\subsection*{Conventions}
Algebras are associative with identity, and modules are unital right
modules. A finite module means a finitely generated module. We write
$\rad K$ for the Jacobson radical of an algebra $K$ and
$\pd_K X$ for the projective dimension of a right $K$-module $X$;
$\gldim K$ is the supremum of these dimensions over all right modules. Unless specified otherwise, dimensions are over $k=\F_2$.
The product $fg$ of homomorphisms means $f\circ g$. Thus
$\Hom_E(M,X)$ is a right $\End_E(M)$-module by precomposition.
For finite $E$-modules $X,Y$, let $\mathcal P(X,Y)$ be the subspace of
maps factoring through a finitely generated projective $E$-module, and put
\[
 \sHom_E(X,Y)=\Hom_E(X,Y)/\mathcal P(X,Y).
\]
We write $\sEnd_E(X)=\sHom_E(X,X)$, with multiplication induced
by composition. We write $\add X$ for the category of direct summands of finite direct
sums of $X$. Complexes are cohomologically graded, with
$X[n]^i=X^{i+n}$. The category $\Kb(\add M)$ is the bounded homotopy
category, and $\Db(\Mod A)$ is the bounded derived category of finite
right $A$-modules. The category $\proj A$ consists of finitely generated
projective right $A$-modules. A complex is perfect if it is isomorphic
in the derived category to a bounded complex of such projectives.

\section{The algebra and its module}

Put
\[
 D=\F_2[\omega]/(\omega^3+\omega+1),\qquad
 \varphi(d)=d^4\quad(d\in D),\qquad
 \beta=1+\omega^2,\quad\gamma=\omega+\omega^2.
\]
The cubic has no root in $\F_2$, so $D$ is a field of order eight and
$\varphi^3=1$. Define
\begin{equation}\label{eq:C}
 C=D[s;\varphi][x]/(s^8,x^2,xs^4+\omega^2s^7),
\end{equation}
where $sd=\varphi(d)s$ and $x$ commutes with $D$ and $s$.
Every displayed ideal defining an algebra is two-sided.

\begin{lemma}\label{lem:algebra}
The algebra $C$ has left $D$-basis
\begin{equation}\label{eq:Cbasis}
 1,s,s^2,s^3,s^4,s^5,s^6,s^7,x,xs,xs^2,xs^3.
\end{equation}
There is a derivation $\partial:C\to C$ given by
\begin{equation}\label{eq:deriv}
 \partial(d)=\partial(s)=0,\qquad
 \partial(x)=\omega xs^3+\beta s^6.
\end{equation}
It satisfies $\partial^2=0$. The algebra
\begin{equation}\label{eq:E}
 E=C[b;\partial]/(b^2-s^3),\qquad bc=cb+\partial(c),
\end{equation}
has dimension $72$, and every element has a unique expression $c+db$
with $c,d\in C$.
\end{lemma}

\begin{proof}
In $C_0=D[s;\varphi][x]/(s^8,x^2)$ put $q=xs^4+\omega^2s^7$.
The ideal generated by $q$ is
\[
 Dq+Dxs^5+Dxs^6+Dxs^7.
\]
Indeed, for $d\in D$ we have $qd=\varphi(d)q$, while
$qs=sq=xs^5$ and $qx=xq=\omega^2xs^7$. The displayed subspace is
stable under multiplication on either side by $D,s,x$. Its four
generators are left $D$-linearly independent in the sixteen-dimensional
left $D$-space $C_0$. This proves \eqref{eq:Cbasis}. In particular,
\begin{equation}\label{eq:reductions}
 xs^4=\omega^2s^7,\qquad xs^i=0\ (i\ge5),\qquad s^8=x^2=0.
\end{equation}

To verify \eqref{eq:deriv}, the two terms of $\partial(x)$ commute
with $D$, since $\varphi^3=1$. The image of the relation $xs-sx$ is
\[
 (\omega+\varphi(\omega))xs^4+
 (\beta+\varphi(\beta))s^7
 =\bigl((\omega+\varphi(\omega))\omega^2+
 \beta+\varphi(\beta)\bigr)s^7=0.
\]
Here $\varphi(\omega)=\omega^2+\omega$ and
$\varphi(\beta)=1+\omega$. Also $x$ commutes with $\partial(x)$,
so the derivative of $x^2$ is zero in characteristic two. The remaining
new relation has derivative
\[
 \partial(xs^4+\omega^2s^7)=\omega xs^7+\beta s^{10}=0.
\]
The field relations and $s^8$ have derivative zero. Thus the derivation
is well-defined. Its only nonzero values on \eqref{eq:Cbasis} are
\begin{equation}\label{eq:derivbasis}
 \partial(x)=\omega xs^3+\beta s^6,
 \qquad \partial(xs)=\gamma s^7.
\end{equation}
Moreover $\partial^2(x)=\omega^2xs^6+\omega\beta s^9=0$.
In characteristic two the square of a derivation is a derivation;
it vanishes on the generators, hence on $C$.

The element $s^3$ is central in $C$ and has derivative zero. In the Ore
extension $C[b;\partial]$,
$b^2c=cb^2+\partial^2(c)=cb^2$, so $b^2-s^3$ is central.
Division by this monic polynomial gives the unique normal form $c+db$.
Consequently $\dim C=3\cdot12=36$ and $\dim E=2\cdot36=72$.
\end{proof}

Let $V=C^2$ as a right $C$-module, with column coordinates $(u,v)$,
and define its right action by $b$ as
\begin{equation}\label{eq:baction}
 (u,v)b=(\partial(u)+sv,\ s^2u+\partial(v)).
\end{equation}
Write $v_1=(1,0)$ and $v_2=(0,1)$.

\begin{lemma}\label{lem:V}
Formula \eqref{eq:baction} defines a right $E$-module of dimension $72$.
It has the presentation
\begin{equation}\label{eq:Vpresentation}
 V=\langle v_1,v_2\mid v_1b=v_2s^2,\ v_2b=v_1s\rangle_E.
\end{equation}
The maps
\begin{equation}\label{eq:maps}
 \tau(u,v)=(v,su),\qquad r(u,v)=bu+sv,
 \qquad j:E\to V,\quad j(a)=v_2a
\end{equation}
are $E$-linear. They give a short exact sequence
\begin{equation}\label{eq:ses}
 0\longrightarrow V\xrightarrow{i=(\tau,r)}V\oplus E
 \xrightarrow{p=(\tau,j)}V\longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
For $z\in V$ and $c\in C$, the derivation rule gives
$(zc)b=(zb)c+z\partial(c)$. Applying \eqref{eq:baction} twice gives
$(zb)b=zs^3$, because $\partial^2=0$ and $\partial(s)=0$.
These are exactly the relations in \eqref{eq:E}.
The two stated relations hold on $v_1,v_2$. Conversely, in the presented
module they reduce any expression to $v_1u+v_2v$ with $u,v\in C$:
use $db=bd+\partial(d)$ and then the two relations to remove $b$ from
each coefficient. Thus the presented module has dimension at most
$2\dim C=72$ and surjects onto the $72$-dimensional module
$C^2$ with \eqref{eq:baction}; this surjection is an isomorphism.

The map $\tau$ is $C$-linear. On the presentation relations its images
are respectively $v_2sb+v_1s^2=0$ and $v_2s^2+v_1b=0$.
The images under $r$ are $b^2+s^3=0$ and $bs+sb=0$.
Thus $\tau$ and $r$ are $E$-linear, as is $j$.
Using the normal form $c+db$ in $E$, the two maps in \eqref{eq:ses} are
\begin{align*}
 i(u,v)&=\bigl((v,su),\ (\partial(u)+sv)+ub\bigr),\\
 p\bigl((a,c),d+eb\bigr)&=(c+se,\ sa+d+\partial(e)).
\end{align*}
The first is injective, since its first $V$-coordinate determines $v$
and its $b$-coefficient determines $u$. The second is surjective:
$p((0,u),v)=(u,v)$. Its kernel consists of the elements with
$c=se$ and $d=sa+\partial(e)$, precisely the elements $i(e,a)$.
This proves exactness. In particular,
\begin{equation}\label{eq:tau-square}
 \tau^2=jr.
\end{equation}
\end{proof}

\begin{lemma}\label{lem:dual}
Every map $V\to E$ has a unique expression
\begin{equation}\label{eq:hcf}
 h_{c,f}(v_1)=fs^2+cb,\qquad
 h_{c,f}(v_2)=cs+fb\qquad(c,f\in C).
\end{equation}
Consequently $\dim\Hom_E(V,E)=72$. Every map from $V$ to a finite
projective $E$-module extends across $i$ in \eqref{eq:ses}.
\end{lemma}

\begin{proof}
Write the images of $v_1,v_2$ as $a+cb,d+fb$, respectively.
The relations \eqref{eq:Vpresentation} say
\[
 (a+cb)b+(d+fb)s^2=0,\qquad
 (a+cb)s+(d+fb)b=0.
\]
Comparing the coefficients of $b$ gives $a=fs^2$ and $d=cs$.
The constant coefficients then vanish by $b^2=s^3$. This proves
\eqref{eq:hcf} and its uniqueness.
For $c\in C$, let $\lambda_c:E\to E$ denote left multiplication by $c$.
The formula can also be written
\[
 h_{c,f}=\lambda_c r+\lambda_f r\tau.
\]
It extends across $i$ by the map
$(\lambda_f r,\lambda_c):V\oplus E\to E$.
Componentwise extension proves the assertion for finite free modules.
For a finite projective module, embed it as a summand of a finite free
module, extend there, and compose with the projection onto the summand.
\end{proof}

\section{The endomorphism calculation}

Let $\mathcal W=\End_C(V)$. An element $F$ is specified by its two
columns $(u_1,u_2),(u_3,u_4)\in C^2$. Let
$R_b:V\to V$ denote right multiplication by the generator $b$. Define
\[
 \mathcal L(F)=R_bF+FR_b.
\]
The derivation rule in \eqref{eq:baction} shows that $\mathcal L(F)$ is
$C$-linear. Its columns are
\begin{equation}\label{eq:L}
 \mathcal L(u_1,u_2,u_3,u_4)=
 \begin{pmatrix}
 \partial(u_1)+su_2+u_3s^2\\
 s^2u_1+\partial(u_2)+u_4s^2\\
 u_1s+\partial(u_3)+su_4\\
 u_2s+s^2u_3+\partial(u_4)
 \end{pmatrix}.
\end{equation}
Since $E$ is generated by $C$ and $b$,
\begin{equation}\label{eq:kerL}
 \End_E(V)=\ker\mathcal L.
\end{equation}

\begin{lemma}\label{lem:end-dim}
The endomorphism space $\End_E(V)$ has dimension $75$ over $\F_2$.
\end{lemma}

\begin{proof}
Use the basis \eqref{eq:Cbasis}, numbered $0,\ldots,11$, and write
$\Phi$ for coefficientwise application of $\varphi$ to a coordinate
column. Let $R,T$ be the $12\times12$ matrices over $D$ of right
multiplication by $s$ and of $\partial$. Their nonzero entries are
\begin{align*}
 &R_{i+1,i}=1\ (0\le i\le6),\quad R_{9,8}=R_{10,9}=R_{11,10}=1,
 \quad R_{7,11}=\omega^2,\\
 &T_{11,8}=\omega,\quad T_{6,8}=\beta,\quad T_{7,9}=\gamma.
\end{align*}
Left multiplication by $s$ is $R\Phi$.
Moreover $R\varphi(R)=R^2$: the difference $\varphi(R)-R$ is supported
at $(7,11)$, and $R$ kills the coordinate vector indexed by $7$.
Thus left multiplication by $s^2$ is $R^2\Phi^2$.

Write the coordinate columns of $u_1,u_2,u_3,u_4$ as
$\mathbf a,\Phi^2(\mathbf b),\mathbf c,\Phi^2(\mathbf d)$, respectively.
Applying $\Phi$ to the second and fourth equations of
$\mathcal L(F)=0$ gives the $D$-linear system
\begin{equation}\label{eq:matrixM}
 \mathsf M\begin{pmatrix}\mathbf a\\\mathbf b\\\mathbf c\\\mathbf d\end{pmatrix}=0,
 \qquad
 \mathsf M=\begin{pmatrix}
 T&R&R^2&0\\
 \varphi(R^2)&\varphi(T)&0&\varphi(R^2)\\
 R&0&T&R\\
 0&\varphi(R)&\varphi(R^2)&\varphi(T)
 \end{pmatrix}.
\end{equation}
Here $\varphi$ acts entrywise on matrices, and the coordinates of the
four columns are denoted by $a_i,b_i,c_i,d_i$, respectively.
The complete solution is
\begin{equation}\label{eq:parameters}
\begin{aligned}
 a_i&=d_i &&(0\le i\le5),\\
 a_6&=d_6+\omega^2(a_{11}+d_{11})+\gamma c_9,&
 a_8&=0,\\
 a_9&=d_9,& a_{10}&=d_{10},\\
 b_0&=0,& b_i&=c_{i-1}\quad(1\le i\le5),\\
 b_6&=c_5+(1+\omega)d_9,& b_8&=b_9=0,\\
 b_{10}&=c_9,& b_{11}&=c_{10}+\gamma d_9,\\
 c_8&=0,&d_8&=0.
\end{aligned}
\end{equation}
These are $23$ distinct dependent coordinates, and none occurs on a
right-hand side. We verify necessity and sufficiency explicitly.

Coordinates $1$--$5$, $9$ and $10$ of the first and third block
equations give
\[
 b_0=0,\quad b_i=c_{i-1}\ (1\le i\le4),\quad b_8=0,
 \quad b_9=c_8,
\]
\[
 a_i=d_i\ (0\le i\le4),\qquad a_8=d_8,\quad a_9=d_9.
\]
Coordinate $6$ of the first and fourth block equations gives
\[
 \beta a_8+b_5+c_4=0,\qquad
 b_5+c_4+(1+\omega)d_8=0.
\]
Their sum is $\gamma a_8=0$, so $a_8=d_8=0$ and $b_5=c_4$.
Coordinate $11$ of the first block gives $b_{10}=c_9$.
Coordinates $6$ and $11$ of the third block give
\[
 a_5+d_5=\beta c_8,\qquad a_{10}+d_{10}=\omega c_8.
\]
Coordinate $7$ of the second block is
\[
 a_5+d_5+\omega(a_{10}+d_{10})+\omega^2b_9=0.
\]
Substitution reduces this to $\beta c_8=0$. Hence
$c_8=b_9=0$, $a_5=d_5$ and $a_{10}=d_{10}$.
Coordinate $7$ of the first and fourth blocks gives
\begin{align*}
 b_6+c_5+\omega^2(b_{11}+c_{10})+\gamma d_9&=0,\\
 b_6+c_5+\omega(b_{11}+c_{10})+\omega^2d_9&=0.
\end{align*}
Since $(1+\omega)\gamma=1$, these equations give
$b_{11}+c_{10}=\gamma d_9$ and $b_6+c_5=(1+\omega)d_9$.
Finally coordinate $7$ of the third block gives the formula for $a_6$.

For sufficiency, all nonzero coordinate formulas for the three
operators are
\begin{align*}
 (Rz)_{i+1}&=z_i\ (0\le i\le5),&
 (Rz)_7&=z_6+\omega^2z_{11},\\
 (Rz)_9&=z_8,& (Rz)_{10}&=z_9,& (Rz)_{11}&=z_{10},\\
 (R^2z)_{i+2}&=z_i\ (0\le i\le4),&
 (R^2z)_7&=z_5+\omega^2z_{10},\\
 (R^2z)_{10}&=z_8,& (R^2z)_{11}&=z_9,\\
 (Tz)_6&=\beta z_8,& (Tz)_7&=\gamma z_9,&(Tz)_{11}&=\omega z_8.
\end{align*}
For $\varphi(R)$ and $\varphi(R^2)$ replace $\omega^2$ by $\omega$;
for $\varphi(T)$ replace $(\beta,\gamma,\omega)$ by
$(1+\omega,\omega^2,\gamma)$. Substituting \eqref{eq:parameters}
makes all coordinates zero except possibly coordinate $7$ of the first
and fourth blocks. Their remaining coefficients of $d_9$ are, respectively,
\[
 (1+\omega)+\omega^2\gamma+\gamma=0,
 \qquad (1+\omega)+\omega\gamma+\omega^2=0.
\]
Thus all four block equations vanish. The
solution has $48-23=25$ free coordinates over $D$. The coordinate
change preceding \eqref{eq:matrixM} is an $\F_2$-linear bijection,
so $\dim\End_E(V)=3\cdot25=75$.
\end{proof}

\begin{proposition}\label{prop:stable}
The ideal $\mathcal P(V,V)$ has dimension $69$, and
\begin{equation}\label{eq:stable-ring}
 \sEnd_E(V)\cong D[t;\sigma]/(t^2),\qquad \sigma(d)=d^2.
\end{equation}
Under this isomorphism $t$ is represented by $\tau$ and $d\in D$
by the endomorphism
\begin{equation}\label{eq:kappa}
 \kappa(d)(u,v)=(d^4u,dv).
\end{equation}
\end{proposition}

\begin{proof}
For $y\in V$, let $h_y:E\to V$ send $1$ to $y$. If the columns of
$F\in\mathcal W$ are $y,z$, formulas \eqref{eq:baction} and
\eqref{eq:L} give
\begin{equation}\label{eq:factorL}
 \mathcal L(F)=h_y r+h_z r\tau.
\end{equation}
Every such map factors through $E\oplus E$. Conversely,
Lemma~\ref{lem:dual} expresses every map $V\to E$ as
$\lambda_c r+\lambda_f r\tau$, so any composite $V\to E\to V$
has the form \eqref{eq:factorL}. Factoring through a finite projective
is equivalent to factoring through a finite free module. Therefore
\[
 \mathcal P(V,V)=\im\mathcal L.
\]
The identity $R_b^2(z)=zs^3$ and the $C$-linearity of $F$ also give
$\mathcal L^2(F)=R_b^2F+FR_b^2=0$.
Since $\dim\mathcal W=4\dim C=144$, Lemma~\ref{lem:end-dim} yields
\[
 \dim\mathcal P(V,V)=144-75=69,\qquad
 \dim\sEnd_E(V)=75-69=6.
\]

The relations $sd=d^4s$ and $bd=db$ show that \eqref{eq:kappa}
preserves \eqref{eq:Vpresentation}. These maps embed $D$ in
$\End_E(V)$, and direct multiplication gives
\begin{equation}\label{eq:twist}
 \tau\kappa(d)=\kappa(d^2)\tau.
\end{equation}
Every entry in \eqref{eq:L} has zero coefficient of the basis element
$1$ in \eqref{eq:Cbasis}; this follows from \eqref{eq:derivbasis}
and multiplication by $s$. In particular, both constant coefficients
in its second column are zero. The second column of
$\kappa(d)+\tau\kappa(e)$ has constant coefficients $(e,d)$.
Consequently the six-dimensional subspace
$\kappa(D)+\tau\kappa(D)$ meets $\mathcal P(V,V)$ in zero.
It maps isomorphically onto the stable endomorphism space.
Finally \eqref{eq:tau-square} makes $\tau^2$ zero in the quotient,
and \eqref{eq:twist} gives its multiplication. This proves
\eqref{eq:stable-ring}.
\end{proof}

\section{Stable morphisms and approximations}

Write
\[
 \mathcal R=D[t;\sigma]/(t^2),\qquad \sigma(d)=d^2,
\]
and identify it with $\sEnd_E(V)$ by
Proposition~\ref{prop:stable}. Precomposition makes
$\sHom_E(V,X)$ a right $\mathcal R$-module for every finite $E$-module $X$.

\begin{lemma}\label{lem:free}
For every finite right $E$-module $X$, the right
$\mathcal R$-module $\sHom_E(V,X)$ is free of finite rank.
\end{lemma}

\begin{proof}
Put $W=\sHom_E(V,X)$ and let $T:W\to W$ be right multiplication by $t$.
We first prove $\ker T=\im T$. If a representative $g:V\to X$ has
$[g\tau]=0$, write $g\tau=ba$ with $a:V\to Q$, $b:Q\to X$ and
$Q$ finite projective. By Lemma~\ref{lem:dual}, there is
$a':V\oplus E\to Q$ with $a'i=a$. The map
\[
 (g,0)-ba':V\oplus E\longrightarrow X
\]
kills $i$, so the exact sequence \eqref{eq:ses} gives a map $h:V\to X$
with $(g,0)-ba'=hp$. Restricting to the $V$ summand and passing to
stable morphisms yields $[g]=[h\tau]$. The reverse inclusion follows
from $t^2=0$.

The map $T$ is $\sigma^{-1}$-semilinear; explicitly,
\begin{equation}\label{eq:semilinear}
 T(wd)=T(w)\sigma^{-1}(d).
\end{equation}
Choose a right $D$-basis $z_1,\ldots,z_m$ of $\im T$ and elements
$h_1,\ldots,h_m\in W$ with $T(h_i)=z_i$.
If $\sum_i h_i a_i+\sum_i z_i b_i=0$, applying $T$ gives
$\sum_i z_i\sigma^{-1}(a_i)=0$, so all $a_i$ vanish; then all $b_i$
vanish. These $2m$ elements also span $W$. Indeed, if
$T(w)=\sum_i z_i c_i$, then
$w-\sum_i h_i\sigma(c_i)$ belongs to $\ker T=\im T$.
Thus $h_1,\ldots,h_m$ are a right $\mathcal R$-basis, because
$1,t$ form a right $D$-basis of $\mathcal R$.
\end{proof}

\begin{lemma}\label{lem:approx}
For every finite $E$-module $X$, there is a surjective map
\[
 f:B=V^m\oplus E^s\longrightarrow X
\]
with the following properties:
\begin{enumerate}
\item Every map from an object of $\add(E\oplus V)$ to $X$ factors
through $f$.
\item Every map $u:V\to B$ with $fu=0$ factors through a finite
projective $E$-module.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose representatives $g_1,\ldots,g_m:V\to X$ for a free
$\mathcal R$-basis of $\sHom_E(V,X)$.
Choose a $k$-basis $q_1,\ldots,q_s$ of $\Hom_E(E,X)$ and let
$f=(g_1,\ldots,g_m,q_1,\ldots,q_s)$.
The $E$ components make $f$ surjective: under
$\Hom_E(E,X)\cong X$, their images of $1$ span $X$.
Every map $E\to X$ factors through these components.
For a map $g:V\to X$, express its stable class as
$[g]=\sum_i[g_i]r_i$ with $r_i\in\mathcal R$ and lift each $r_i$
to an endomorphism of $V$. The difference factors through a finite
projective, hence through $E^n$ for some $n$. Every component $E\to X$
of that factorization is a $k$-linear combination of the $q_j$ and
therefore factors through $f$. This proves (1), first for $E,V$, then
for their finite sums and direct summands.

For (2), write the $V$ components of $u$ as
$u_1,\ldots,u_m\in\End_E(V)$. In the stable morphism space,
$fu=0$ gives
$\sum_i[g_i][u_i]=0$.
Freeness forces $[u_i]=0$ for every $i$. The $E$ components of $u$
already factor through $E$. Combining the finitely many factorizations
shows that $u$ factors through a finite projective module.
\end{proof}

\section{An algebra of finite global dimension}\label{sec:finite-global}

\subsection{A finite completion}
We first specify the module used in Iyama's completion theorem. Put
\begin{equation}\label{eq:iteration}
 N_0=E\oplus V,\qquad
 N_{r+1}=\sum_{a\in\rad\End_E(N_r)}a(N_r)\quad(r\geq0).
\end{equation}
Each summand in this formula is an $E$-submodule of $N_r$. If $N_r\ne0$,
the inclusion $N_{r+1}\subset N_r$ is strict. Indeed, set
$J_r=\rad\End_E(N_r)$, acting on $N_r$ by evaluation on the left.
The algebra $\End_E(N_r)$ is finite-dimensional, so $J_r^q=0$ for some
$q$. If $J_rN_r=N_r$, repeated substitution would give
$N_r=J_r^qN_r=0$, a contradiction.

Every $N_r$ is a right $D$-vector space and $\dim_D N_0=48$.
Consequently the least $m$ with $N_m=0$ satisfies $m\leq48$.
Define
\begin{equation}\label{eq:completion}
 Y=\bigoplus_{r=1}^{m-1}N_r,\qquad
 M=\bigoplus_{r=0}^{m-1}N_r=E\oplus V\oplus Y,
 \qquad B_0=\End_E(M).
\end{equation}
Iyama's lemma \cite[\S2.2]{Iyama} states that the endomorphism algebra
of this direct sum is quasi-hereditary and has global dimension at most
$2m-2$. Apply its left-module formulation to $E^{\mathrm{op}}$; the
sum-of-images formula \eqref{eq:iteration} gives exactly the same
submodules under this identification. Reversing the convention for
endomorphism composition replaces the endomorphism algebra by its
opposite; its radical as a set of maps and its global dimension are
unchanged. In particular,
\begin{equation}\label{eq:completion-finite}
 \gldim B_0\leq2m-2<\infty.
\end{equation}

The construction \eqref{eq:iteration} uses finite operations. The
endomorphism spaces are obtained by imposing commutation with the
matrices defining the $E$-action. For any such finite algebra $K$, its
radical is determined by
\[
 a\in\rad K\quad\Longleftrightarrow\quad
 1-ba\in K^\times\ \text{for every }b\in K,
\]
where $K^\times$ is the group of invertible elements. Since $k=\F_2$,
this is a finite test. Thus \eqref{eq:iteration} specifies $Y$ from the
displayed algebra and module.

\subsection{The tilting complex and its endomorphism algebra}
Fix bases and representatives as in Lemma~\ref{lem:approx}, let
$f:B\to Y$ be the resulting map, and put
\begin{equation}\label{eq:T}
 C_f=[B\xrightarrow{f}Y]\quad\text{in degrees }0,1,
 \qquad T=E[0]\oplus V[0]\oplus C_f.
\end{equation}
A complex in $\Kb(\add M)$ is called tilting if its morphisms to all
its nonzero shifts vanish and it generates $\Kb(\add M)$ under shifts,
cones, finite direct sums and direct summands. Define
\begin{equation}\label{eq:A}
 A=\End_{\Kb(\add M)}(T).
\end{equation}

This definition also gives a presentation by finite matrices. Write
$P=E\oplus V\oplus B$ and $d=(0,0,f):P\to Y$, so that $T=[P\xrightarrow{d}Y]$.
Then
\begin{equation}\label{eq:matrix-algebra}
 A\cong
 \frac{\{(a,c)\in\End_E(P)\times\End_E(Y): da=cd\}}
      {\{(hd,dh):h\in\Hom_E(Y,P)\}}.
\end{equation}
The numerator is the algebra of chain maps, with componentwise
composition. A homotopy from a chain map to zero consists of a single
map $h:Y\to P$, and its two components are $hd$ and $dh$.
These pairs form a two-sided ideal: multiplication on the left by
$(a,c)$ replaces $h$ by $ah$, and multiplication on the right replaces
it by $hc$, using $da=cd$. This proves \eqref{eq:matrix-algebra}.
It also proves that $A$ is an ordinary finite-dimensional $k$-algebra.

\begin{lemma}\label{lem:tilting}
The complex $T$ is tilting in $\Kb(\add M)$, and $A$ has finite
global dimension.
\end{lemma}

\begin{proof}
The functor $\Hom_E(M,-)$ gives an equivalence
$\add M\simeq\proj B_0$, and hence an equivalence of bounded homotopy
categories. We verify the tilting conditions before applying this functor.
Let $Z$ and $Z'$ be objects of $\add(E\oplus V)$, considered in
degree zero. A map $Z[0]\to C_f[1]$ is a map $Z\to Y$, which factors as
$fh$ by Lemma~\ref{lem:approx}(1); $h:Z\to B$ is its null-homotopy.
A map $C_f\to C_f[1]$ has only one possible component $B\to Y$.
It too factors through $f$, since $B\in\add(E\oplus V)$, and the
factorization is a null-homotopy. The degree supports give
$\Hom(Z[0],Z'[1])=\Hom(C_f,Z[1])=0$.

For negative shifts, a chain map $C_f\to Z[-1]$ has a component
$g:Y\to Z$ satisfying $gf=0$. Since $f$ is surjective, $g=0$.
A chain map $C_f\to C_f[-1]$ likewise has a component $g:Y\to B$
satisfying $gf=0$ and $fg=0$; the first equation gives $g=0$.
Degree supports give
$\Hom(Z[0],C_f[-1])=\Hom(Z[0],Z'[-1])=0$.
For shifts of absolute value at least two, all possible components
vanish by degree supports. Thus
\[
 \Hom_{\Kb(\add M)}(T,T[n])=0\qquad(n\ne0).
\]
The summands $E[0],V[0]$ generate $B[0]$ under finite sums and direct
summands. The triangle
\[
 C_f\longrightarrow B[0]\xrightarrow{f}Y[0]\longrightarrow C_f[1]
\]
then gives $Y[0]$. Hence $T$ generates $\Kb(\add M)$ as a thick
subcategory.

Rickard's theorem \cite[Theorem~6.4 and Corollary~8.3]{Rickard}
yields an equivalence
\[
 \Db(\Mod A)\simeq\Db(\Mod B_0)
\]
which restricts to an equivalence of the bounded categories of finite
projectives. Since $B_0$ has finite global dimension, every bounded
complex of finite $B_0$-modules is perfect. Therefore every simple
$A$-module has finite projective dimension. There are finitely many
such simple modules up to isomorphism; let $n$ be the maximum of
their projective dimensions.

For completeness this also bounds the projective dimensions of all
right $A$-modules, including infinite ones. Let $J=\rad A$ and choose
$\ell$ with $J^\ell=0$. Every right module $X$ has a filtration by
$XJ^i$ whose factors are semisimple $A/J$-modules. Each factor is a
direct sum of simple modules and has projective dimension at most $n$,
by taking direct sums of their projective resolutions. The horseshoe
lemma applied to this finite filtration gives $\pd_A X\le n$.
Consequently $\gldim A\le n<\infty$.
\end{proof}

\begin{lemma}\label{lem:corner}
Let $e\in A$ be the projection of $T$ onto $V[0]$. Then
\[
 A/A(1-e)A\cong\mathcal R.
\]
\end{lemma}

\begin{proof}
Endomorphisms of $V[0]$ have no nonzero null-homotopies, so
$eAe=\End_E(V)$. The natural quotient is
\[
 A/A(1-e)A\cong eAe/eA(1-e)Ae.
\]
Indeed, the inclusion $eAe\hookrightarrow A$ followed by the quotient
map is surjective, since modulo $A(1-e)A$ every element equals its
$e$-corner. Its kernel is $eAe\cap A(1-e)A=eA(1-e)Ae$.

The ideal $eA(1-e)Ae$ consists of sums of compositions through $E[0]$
and $C_f$. The former generate $\mathcal P(V,V)$, because every finite
projective $E$-module is a summand of a finite sum of $E$.
A chain map $V[0]\to C_f$ is a map $u:V\to B$ with $fu=0$.
A chain map $C_f\to V[0]$ is represented by a map $v:B\to V$.
Their composite is $vu$, and Lemma~\ref{lem:approx}(2) says that $u$
factors through a finite projective $E$-module. Thus every such
composition belongs to $\mathcal P(V,V)$ as well. This argument
applies to representatives of all homotopy classes. It proves
$eA(1-e)Ae=\mathcal P(V,V)$, and
Proposition~\ref{prop:stable} gives the asserted isomorphism.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $A$ be \eqref{eq:A}. It has finite global dimension by
Lemma~\ref{lem:tilting}, and Lemma~\ref{lem:corner} gives a surjective
algebra map $A\to\mathcal R$. The ideal $tD$ has square zero and
$\mathcal R/tD\cong D$. It is therefore the radical of $\mathcal R$:
a nilpotent ideal is contained in the radical, and a field quotient
has zero radical. As right $\mathcal R$-modules, the map
\[
 D\longrightarrow tD,\qquad d\longmapsto td
\]
is an isomorphism when $D$ has the quotient action. Indeed, $1,t$
are a right $D$-basis of $\mathcal R$, and for $a,b,d\in D$ we have
$(td)(a+tb)=tda$, which is the image of $d(a+tb)=da$. Thus
\begin{equation}\label{eq:nonsplit}
 0\longrightarrow D\longrightarrow\mathcal R\longrightarrow D
 \longrightarrow0
\end{equation}
is a self-extension of the simple right module $D$.
The inclusion is $D\to\mathcal R$, $d\mapsto td$, and the last map
is the quotient map. A section would send $1$ to an element $1+td$ for some
$d\in D$. Right multiplication by $t$ kills $1$ in the quotient $D$,
but $(1+td)t=t\ne0$ in $\mathcal R$, contradicting linearity. Hence \eqref{eq:nonsplit} is nonsplit.
Inflate \eqref{eq:nonsplit} along $A\to\mathcal R$.
An $A$-linear section would be $\mathcal R$-linear, since the action
factors through this surjection; hence the inflated extension is also
nonsplit. Let $L=D$ with this inflated action. Since $A\to\mathcal R$
is surjective, the $A$-submodules of $L$ are exactly its
$\mathcal R$-submodules. These are the right $D$-subspaces of the
one-dimensional right $D$-space $D$, so $L$ is simple. The same
surjectivity gives
\[
 \End_A(L)=\End_{\mathcal R}(D)=\End_D(D)\cong D,
\]
and $\dim_k L=[D:k]=3$. The nonsplit extension represents a nonzero
element of $\Ext_A^1(L,L)$. This proves all assertions.
\end{proof}

\section{The coefficient field and the loop}\label{sec:field}

The twist in \eqref{eq:stable-ring} describes the role of the ground
field directly. Let $\overline{k}$ be an algebraic closure of $k$.
Since $D/k$ is separable of degree three,
\[
 D\otimes_k\overline{k}\cong\overline{k}^{\,3}.
\]
The extended automorphism $\sigma\otimes1$ permutes the three primitive idempotents
cyclically. If $\epsilon_0,\epsilon_1,\epsilon_2$ denote them, numbered
so that $\sigma(\epsilon_i)=\epsilon_{i+1}$, then
\[
 t\epsilon_i=\epsilon_{i+1}t
 \qquad(i\bmod3).
\]
Thus $\mathcal R\otimes_k\overline{k}$ has square-zero radical with
three off-diagonal components $\overline{k}\,t\epsilon_i$.
Let $S_i$ be the one-dimensional right module given by the $i$-th
factor of $\overline{k}^{\,3}$. The scalar extension of
\eqref{eq:nonsplit} is the direct sum of
\[
 0\longrightarrow S_i\longrightarrow
 \epsilon_{i+1}(\mathcal R\otimes_k\overline{k})
 \longrightarrow S_{i+1}\longrightarrow0
 \qquad(i\bmod3).
\]
The middle term has basis $\epsilon_{i+1},t\epsilon_i$; its radical
is $\overline{k}\,t\epsilon_i$, and
$\epsilon_{i+1}t=t\epsilon_i\ne0$. Thus each sequence is nonsplit
and joins distinct simple modules. This identifies the Frobenius
cycle represented by the self-extension over $k$.

The radical-square corner can also be described directly. Put
$J=\rad A$. The quotient map $A\to\mathcal R$ sends $J$ onto $tD$:
the image of $J$ is nilpotent, and its quotient is a quotient of the
semisimple algebra $A/J$. Since $(tD)^2=0$, this map factors through
$A/J^2$. Choose a primitive idempotent $e_0$ with $Le_0\ne0$.
If the Wedderburn block corresponding to $L$ is $M_q(D)$, its simple
module has $k$-dimension $q\dim_kD$. Both $\dim_kL$ and $\dim_kD$
are three, so $q=1$. Thus $e_0$ is basic: $e_0A$ is not isomorphic
to a direct summand of $(1-e_0)A$. Its image in the local algebra
$\mathcal R$ is a nonzero idempotent, hence is $1$. We obtain a
surjection
\[
 e_0(A/J^2)e_0\longrightarrow\mathcal R.
\]
The target satisfies $t\omega=\omega^2t\ne\omega t$, so this
radical-square corner is noncommutative.

\appendix
\section{A SageMath verification of the scalar system}\label{app:sage}

The following complete program checks the matrix in \eqref{eq:matrixM}
and the parametrization \eqref{eq:parameters}. It constructs a matrix
$N$ whose columns are the $25$ parameter vectors, verifies $\mathsf MN=0$
and $\rank N=25$, and exhibits a $23\times23$ minor of $\mathsf M$
with determinant one. These identities verify both bounds for
$\rank\mathsf M=23$.
It also checks that the two constant-coordinate functionals
used in Proposition~\ref{prop:stable} have independent restrictions
to the kernel.

\begin{lstlisting}[language=Python]
# SageMath: sage rank_certificate.sage
from sage.all import GF, PolynomialRing, matrix, vector, block_matrix

P = PolynomialRing(GF(2), 'z')
z = P.gen()
D = GF(8, 'w', modulus=z**3 + z + 1)
w = D.gen()
R = matrix(D, 12, 12)
T = matrix(D, 12, 12)
for i in range(7):
    R[i + 1, i] = 1
for i in range(8, 11):
    R[i + 1, i] = 1
R[7, 11] = w**2
T[11, 8] = w
T[6, 8] = 1 + w**2
T[7, 9] = w + w**2
phi = lambda X: X.apply_map(lambda a: a**4)
Z = matrix(D, 12, 12)
R2 = R * R
assert R * phi(R) == R2
M = block_matrix([[T, R, R2, Z],
                  [phi(R2), phi(T), Z, phi(R2)],
                  [R, Z, T, R],
                  [Z, phi(R), phi(R2), phi(T)]])

# Coordinates are a_0,...,a_11,b_0,...,d_11.
free = [7, 11, 19]
free += [24 + i for i in range(12) if i != 8]
free += [36 + i for i in range(12) if i != 8]
def column(j):
    q = vector(D, 48)
    q[j] = 1
    for i in range(6):
        q[i] = q[36 + i]
    q[6] = q[42] + w**2*(q[11] + q[47])
    q[6] += (w + w**2)*q[33]
    q[9], q[10] = q[45], q[46]
    for i in range(1, 6):
        q[12 + i] = q[24 + i - 1]
    q[18] = q[29] + (1 + w)*q[45]
    q[22] = q[33]
    q[23] = q[34] + (w + w**2)*q[45]
    return q
N = matrix(D, [column(j) for j in free]).transpose()
assert M.nrows() == M.ncols() == 48
assert len(free) == 25
assert M.rank() == 23
assert N.rank() == 25
assert M * N == matrix(D, 48, 25)
assert N.matrix_from_rows([24, 36]).rank() == 2
rows = [1, 2, 3, 4, 5, 6, 7, 9, 10, 11, 14, 15,
        16, 17, 18, 19, 22, 23, 30, 31, 35, 42, 43]
cols = [i for i in range(48) if i not in free]
assert M.matrix_from_rows_and_columns(rows, cols).det() == 1
print('rank(M) = 23; dim_D ker(M) = 25')
print('dim_F2 End_E(V) = 75; dim_F2 P(V,V) = 69')
print('dim_F2 stable End_E(V) = 6; constant projection rank = 2')
\end{lstlisting}


\begin{thebibliography}{99}
\bibitem{ARS}
M.~Auslander, I.~Reiten and S.~O.~Smal\o,
\emph{Representation Theory of Artin Algebras}, Cambridge Studies in
Advanced Mathematics~36, Cambridge University Press, Cambridge, 1995.
\href{https://doi.org/10.1017/CBO9780511623608}{doi:10.1017/CBO9780511623608}.

\bibitem{BFGZ}
W.~D.~Burgess, K.~R.~Fuller, E.~L.~Green and D.~Zacharia,
Left monomial rings---a generalization of monomial algebras,
\emph{Osaka J. Math.} \textbf{30} (1993), 543--558.
\href{https://doi.org/10.18910/4666}{doi:10.18910/4666}.

\bibitem{GGZ}
E.~L.~Green, W.~H.~Gustafson and D.~Zacharia,
Artin rings of global dimension two,
\emph{J. Algebra} \textbf{92} (1985), 375--379.
\href{https://doi.org/10.1016/0021-8693(85)90127-9}{doi:10.1016/0021-8693(85)90127-9}.

\bibitem{Igusa}
K.~Igusa, Notes on the no loops conjecture,
\emph{J. Pure Appl. Algebra} \textbf{69} (1990), 161--176.
\href{https://doi.org/10.1016/0022-4049(90)90040-O}{doi:10.1016/0022-4049(90)90040-O}.

\bibitem{ILP}
K.~Igusa, S.~Liu and C.~Paquette,
A proof of the strong no loop conjecture,
\emph{Adv. Math.} \textbf{228} (2011), 2731--2742.
\href{https://doi.org/10.1016/j.aim.2011.06.042}{doi:10.1016/j.aim.2011.06.042}.

\bibitem{Iyama}
O.~Iyama, Finiteness of representation dimension,
\emph{Proc. Amer. Math. Soc.} \textbf{131} (2003), 1011--1014.
\href{https://doi.org/10.1090/S0002-9939-02-06616-9}{doi:10.1090/S0002-9939-02-06616-9}.

\bibitem{Lenzing}
H.~Lenzing, Nilpotente Elemente in Ringen von endlicher globaler Dimension,
\emph{Math. Z.} \textbf{108} (1969), 313--324.
\href{https://doi.org/10.1007/BF01112536}{doi:10.1007/BF01112536}.

\bibitem{LM}
S.~Liu and J.-P.~Morin, The strong no loop conjecture for special biserial algebras,
\emph{Proc. Amer. Math. Soc.} \textbf{132} (2004), 3513--3523.
\href{https://doi.org/10.1090/S0002-9939-04-07512-4}{doi:10.1090/S0002-9939-04-07512-4}.

\bibitem{MP}
N.~Marmaridis and A.~Papistas,
Extensions of abelian categories and the strong no-loops conjecture,
\emph{J. Algebra} \textbf{178} (1995), 1--20.
\href{https://doi.org/10.1006/jabr.1995.1338}{doi:10.1006/jabr.1995.1338}.

\bibitem{Rickard}
J.~Rickard, Morita theory for derived categories,
\emph{J. London Math. Soc.} (2) \textbf{39} (1989), 436--456.
\href{https://doi.org/10.1112/jlms/s2-39.3.436}{doi:10.1112/jlms/s2-39.3.436}.

\bibitem{Schroer}
J.~Schr\"oer, \emph{Atlas of Finite-Dimensional Algebras},
version of December 29, 2023, \S13.4.
\url{https://www.math.uni-bonn.de/people/schroer/fd-atlas-files/FD_Atlas.pdf}.

\bibitem{Skorodumov}
D.~Skorodumov, The strong no loop conjecture for mild algebras,
\emph{J. Algebra} \textbf{336} (2011), 301--320.
\href{https://doi.org/10.1016/j.jalgebra.2011.03.024}{doi:10.1016/j.jalgebra.2011.03.024}.

\bibitem{Zacharia}
D.~Zacharia, Special monomial algebras of finite global dimension,
in \emph{Perspectives in Ring Theory}, NATO ASI Series C~233,
Kluwer Academic Publishers, Dordrecht, 1988, 375--378.
\href{https://doi.org/10.1007/978-94-009-2985-2_32}{doi:10.1007/978-94-009-2985-2\_32}.
\end{thebibliography}
\end{document}